\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,microtype,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\mathsf T}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rad}{\operatorname{spr}}

\title{Discrete Zolotarev numbers and prime-power congruences for a tiling polynomial}
\author{Sultan Zhanakhmetov\\\small Independent researcher, Almaty, Kazakhstan\\
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
The generating polynomial for winding loops in a tiled half-hexagon is a determinant of three triangular Pascal matrices. Their product equals the absolute interpolation matrix for reflection of a half-integer grid. Thus the square of the zero nearest the origin is the last positive Zolotarev number of the grid and its reflection. For $p\mid N$ we prove a coefficientwise recurrence modulo $p^{2v_p(N)}$ by separating the last base-$p$ digit. At the prime two this precision is exact for every even size. At odd prime-power sizes the linear coefficient extends a congruence stated by Sun for sums of central Delannoy numbers.
\end{abstract}

\section{A separation problem and a counting problem}
For a finite positive set $X$, write
\[
 Z_k(X,-X)=\inf_r\ \max_{x\in X}|r(x)|\max_{x\in X}|1/r(-x)|.
\]
Here $r$ ranges over nonzero reduced complex rational functions of numerator and denominator degrees at most $k$, with no pole on $X$ and no zero on $-X$. At a pole on $-X$ use the continuous value of the reciprocal. We study $k=N-1$ for $N=|X|\ge2$. At degree $N$ the infimum is already zero.

Index matrices from $0$ to $N-1$. Let $P=P_N=(\binom{i}{l})$ be the lower triangular Pascal matrix, and put
\[
 D_N(t)=\det(I+tPP^{\tr}P)=\sum_{d=0}^N A_{N,d}t^d.
\]
Di Francesco, Zinn-Justin and Zuber \cite[eqs.~(2.2), (3.4) and Fig.~6]{DF} identify $A_{N,d}$ with the number of rhombus tilings of a half-hexagon of side $N$ with two cut edges glued and exactly $d$ de Bruijn loops winding around the tip. Their $W$ is our $P$ after shifting the indices. Here $t$ marks winding loops.

\begin{theorem}\label{main}
For $X_N=\{i+1/2:0\le i<N\}$ all zeros of $D_N$ are negative real numbers. If $-r_N$ is the zero nearest the origin, then
\[
 Z_{N-1}(X_N,-X_N)=r_N^2=\rad(PP^{\tr}P)^{-2},
\]
where $\rad$ denotes the spectral radius. This Zolotarev number is a totally positive irrational algebraic unit.
\end{theorem}

For example, $D_3(t)=(1+t)(1+16t+t^2)$ gives $r_3=8-3\sqrt7$ and $Z_2=127-48\sqrt7$. 
Section~\ref{basis} proves Theorem~\ref{main} by changing the interpolation basis. Section~\ref{divisor} uses the resulting integer matrix to compute an exact gcd. Our main arithmetic result, Theorem~\ref{lift} in Section~\ref{arith}, gives a congruence modulo $p^{2a}$ for every coefficient of $D_N$ when $a=v_p(N)>0$. Section~\ref{split} proves it by separating the last base-$p$ digit. Section~\ref{correction} computes one further digit of the linear coefficient at prime-power sizes.

The Pascal inverse and the reciprocal spectrum of the two-factor product $PP^{\tr}$ are discussed in \cite[Sections 5--6]{ES}. Bacher and Chapman \cite{BC} study that symmetric product modulo primes. Here the extra factor $P$ changes the reduction at prime-power sizes.

\section{Reflection in the binomial basis}\label{basis}
First allow $x_i=i+b/2$ with $b$ a positive integer. Let $J=\diag((-1)^i)$, and let $T=T_N(b)$ be the entrywise absolute value of the matrix taking polynomial values at the $x_i$ to those at $-x_i$, for degrees below $N$. The signed matrix is $TJ$. In the coordinate $x-b/2$ the reflected argument is $-i-b$, so the Lagrange formula gives
\begin{equation}\label{lag}
 T_{il}=\prod_{a\ne l}\frac{i+b+a}{|l-a|}
 =\binom{i+b+N-1}{N-1-l}\binom{i+b+l-1}{l}.
\end{equation}
The two binomial factors come from $a>l$ and $a<l$, respectively. Reflection twice gives $(TJ)^2=I$. Thus $T$ is integral and $T^{-1}=JTJ$.

To connect this reflection with separation, set
\[
 g_i=\prod_a(x_i+x_a),\quad e_i=\prod_{a\ne i}|x_i-x_a|,\quad
 C_{il}=\frac1{x_i+x_l},\quad \Delta =\diag(g_i/e_i).
\]
Since $T_{il}=g_i C_{il}/e_l$, conjugating by $\diag(e_i)$ gives $\Delta C$, similar to $\Delta ^{1/2}C\Delta ^{1/2}$. The latter is positive definite since $C$ is the Gram matrix of the independent functions $e^{-x_i u}$ on $u>0$. At $k=N-1$ the only subset in \cite[Lemma 2.1]{edge} is the full grid. Hence
\begin{equation}\label{unit}
 Z_{N-1}(X,-X)=\rad(T)^{-2}.
\end{equation}
This number is an eigenvalue of $T^{-2}$, an integral matrix with integral inverse. All roots of its characteristic polynomial are positive, so every algebraic conjugate is positive. Since $N\ge2$, the trial function $r(x)=(x-x_0)/(x+x_0)$ is admissible. For every $x\in X$ we have $|1/r(-x)|=|r(x)|<1$, so $Z_{N-1}(X,-X)<1$. The only positive rational algebraic unit is $1$, hence this Zolotarev number is irrational for every shift considered here.

\begin{proof}[Proof of Theorem~\ref{main}]
Take $b=1$ and evaluate $\binom{x-1/2}{l}$ on the two grids. The identity
\[
 \binom{-1-i}{l}=(-1)^l\binom{i+l}{l}
 =(-1)^l\sum_a\binom ia\binom la
\]
gives $TJP=PP^{\tr}J$. Multiply on the right by $P^{-1}J$ and use binomial inversion $JP^{-1}J=P$ to obtain
\[
 \boxed{T=PP^{\tr}JP^{-1}J=PP^{\tr}P}.
\]
Thus $D_N(t)=\det(I+tT)$. Its zeros are the negative reciprocals of the eigenvalues of $T$. Apply \eqref{unit}.
\end{proof}

\begin{corollary}
As $N\to\infty$,
\[
 r_N=\sqrt{16\sqrt2\,\pi N}\,(1+\sqrt2)^{-2N}\bigl(1+O(N^{-1})\bigr).
\]
\end{corollary}
\begin{proof}
The separation ratio is invariant under scaling all nodes by $1/N$. Take $j=0$ and $L_0=1$ in the Hilbert-grid case of \cite[Theorem 1]{edge}, then take the positive square root.
\end{proof}

\section{An exact divisor}\label{divisor}
From now on $T=T_N(1)$. Write $R_N$ for reversal of the coordinates. The key simplification is that at a prime-power size, reflection reduces to a permutation.

\begin{theorem}\label{gcd}
Let $g_N$ be the positive gcd of the entries of $T^2-I$. Then
\[
 g_N=\begin{cases}
 2p& N=p^a\text{ for an odd prime }p,\ a\ge1,\\
 2&\text{otherwise}.
 \end{cases}
\]
In particular $(r_N^2-1)/g_N$ is an algebraic integer.
\end{theorem}
\begin{proof}
Since $T^2-I=T(T-JTJ)$ and $T$ is unimodular, $g_N/2$ is the gcd of the $T_{il}$ with $i+l$ odd. The first row is $T_{0l}=\binom N{l+1}$. In this row we use odd $l$, so the lower index $l+1$ is even. For even $N$ the selected entries include $T_{0,N-1}=\binom NN=1$. For odd $N$, each odd $m$ with $1\le m<N$ has an even complement $N-m$, and $\binom Nm=\binom N{N-m}$. Thus the selected entries contain every value of $\binom Nm$ for $1\le m<N$.

For any prime $p$, write $N=p^a m$ with $p\nmid m$. Modulo $p$,
$(1+x)^N=(1+x^{p^a})^m$. If $m>1$, the internal coefficient at $p^a$ is nonzero modulo $p$. For $m=1$, all internal coefficients vanish modulo $p$, and
\[
 \binom{p^a}{p^{a-1}}=p\binom{p^a-1}{p^{a-1}-1}
\]
has valuation exactly one by expanding $(1+x^{p^a})/(1+x)$ modulo $p$. This proves the upper bound.

For $q=p^a$ and $0\le l<q$, Vandermonde's identity gives $\binom{u+q}{l}\equiv\binom ul\pmod p$ for every integer $u$, including negative arguments. Thus evaluation at $-1-i$ agrees modulo $p$ with evaluation at $q-1-i$ on the binomial basis. Since $P_q$ is unimodular,
\begin{equation}\label{reflect}
 T_q(1)J\equiv R_q\pmod p.
\end{equation}
For odd $q$ the reversal has support only at even index sums. This proves the missing divisibility. Finally $T^{-1}=JTJ$ makes $r_N^2$ an eigenvalue of $T^2$, so the assertion follows from the integral matrix $(T^2-I)/g_N$.
\end{proof}

The exact gcd concerns the matrix entries. It gives a divisibility statement for the individual algebraic unit without asserting its maximality there.

\section{The arithmetic theorem}\label{arith}
The matrix identity gives a polynomial recurrence with a modulus that grows with the valuation of the size. Throughout, congruences of polynomials hold coefficient by coefficient. Write $C_N=[t]D_N(t)$, with $D_1(t)=1+t$. For an odd prime $p$ put
\[
 \epsilon_p=(-1)^{(p-1)/2},\qquad
 \mathcal R_p(G)=G(t)^{(p+\epsilon_p)/2}G(-t)^{(p-\epsilon_p)/2}.
\]
\begin{theorem}\label{lift}
Let $N=pn$ and $a=v_p(N)\ge1$. Then
\begin{equation}\label{recur}
 D_N(t)\equiv
 \begin{cases}
 \mathcal R_p(D_n),& p>2,\\
 (1+t^2)^n,&p=2
 \end{cases}
 \pmod{p^{2a}}.
\end{equation}
For $p=2$ one has $v_2(C_N)=2a$.
\end{theorem}
Thus for even $N$ the number of tilings with any odd number of winding loops is divisible by $2^{2a}$. With $2j$ winding loops it is congruent to $\binom{N/2}{j}$ modulo the same power.

For odd $p$, $m\ge1$ and $0\le b<a$, successive substitution gives
\begin{equation}\label{iterate}
 D_{mp^a}\equiv\mathcal R_p^{\circ(a-b)}(D_{mp^b})\pmod{p^{2b+2}}.
\end{equation}
Indeed, the weakest precision occurs in the step from $mp^b$ to $mp^{b+1}$. At $b=0$ the exponents on $D_m(t)$ and $D_m(-t)$ are $(p^a\pm\epsilon_p^a)/2$, by adding and subtracting the two exponents at each step. One cannot generally retain precision $p^{2a}$ after eliminating all intermediate sizes. For example $C_{27}\equiv17\pmod{27}$, whereas $[t]\mathcal R_3^{\circ3}(D_1)=-1$. The single step gives $C_{27}\equiv-C_9\equiv422\pmod{729}$.

The first coefficient connects the theorem to the central Delannoy numbers $\delta_i$. Cyclicity of the trace and $(P^2)_{ij}=2^{i-j}\binom ij$ for $i\ge j$ give
\begin{equation}\label{del}
 C_N=\operatorname{tr}(P^{\tr}P^2)=\sum_{i=0}^{N-1}\delta_i,\qquad
 \delta_i=\sum_{j=0}^i 2^j\binom ij^2.
\end{equation}
The last sum also equals $\sum_k\binom ik\binom{i+k}k$ by expanding $\binom{i+k}k=\sum_j\binom ij\binom kj$.
Let $\operatorname{sech}x=\sum_{j\ge0}E_jx^j/j!$. Sun \cite[Remark 1.1]{Sun} states the congruence
\[
 \sum_{i=0}^{p-1}\delta_i\equiv\epsilon_p-p^2E_{p-3}\pmod{p^3}.
\]
This is precisely the case $a=1$ below. We include it in the proof to exhibit the effect of subsequent digits.

\begin{theorem}\label{sunlift}
For odd $p$ and $a\ge1$,
\[
 C_{p^a}-\epsilon_p C_{p^{a-1}}\equiv p^{2a}
 \begin{cases}
 -E_{p-3},&p\ge5,\\
 2,&p=3,\ a=1,\\
 1,&p=3,\ a\ge2
 \end{cases}
 \pmod{p^{2a+1}}.
\]
Consequently, at $N=p^a$ the modulus of \eqref{recur} is sharp for $p=3$ and for $p\ge5$ with $p\nmid E_{p-3}$.
\end{theorem}

\paragraph{A partial sum for Catalan's constant.}
For $p\ge5$ the correction in Theorem~\ref{sunlift} is congruent to $-2$ times a partial sum of the series for Catalan's constant $G$,
\[
 -E_{p-3}\equiv -2\sum_{k=0}^{(p-3)/2}\frac{(-1)^k}{(2k+1)^2}\pmod p.
\]
Indeed, pair $k$ with $p-1-k$ in the alternating power sum in Section~\ref{correction}. The signs agree, the exponent $p-3$ is even, and the middle term vanishes modulo $p$. Fermat's theorem gives the displayed reciprocals.

\section{Splitting the last base-\texorpdfstring{$p$}{p} digit}\label{split}
We prove Theorem~\ref{lift}. Work over the $p$-adic integers and take matrix inverses involving the variable $t$ in formal power series at zero. The binomial form of the interpolation matrix gives a useful cancellation between row and column factors. Write $T_n=T_n(1)$ and set
\[
 A_n(i)=\binom{n+i}i,\quad B_n(j)=\binom{n-1}j,\quad
 (T_n)_{ij}=\frac{n A_n(i)B_n(j)}{i+j+1}.
\]
The last equality follows by expanding \eqref{lag}. In particular the displayed quotient is integral even if $p\mid i+j+1$.

Put $N=pn$ and use the indices $pi+r,pj+s$ with $0\le r,s<p$. Separate the multiples of $p$ in the two binomial products. This gives
\[
 A_N(pi+r)=A_n(i)U_{pi+r},\qquad
 B_N(pj+s)=(-1)^{(p-1)j+s} B_n(j)V_{pj+s},
\]
where $U_k$ and $V_k$ collect the factors left after extracting the terms with $p\mid l$ and separating the sign in the second product. Explicitly,
\[
 U_k=\prod_{\substack{1\le l\le k\\p\nmid l}}(1+N/l),
 \qquad V_k=\prod_{\substack{1\le l\le k\\p\nmid l}}(1-N/l).
\]
Both factors are $1$ modulo $p^a$. Their product is $1$ modulo $p^{2a}$.

\subsection{Conjugation and the determinant}
Let $S_{rs}=(-1)^s{\bf1}_{r+s=p-1}$ and put $U=\diag(U_k)$. The $(pi+r,pj+s)$ entry of $U^{-1}T_NU$ is
\begin{equation}\label{digit}
 \frac{N A_n(i)B_n(j)(-1)^{(p-1)j+s}}{p(i+j+1)+r+s+1-p}\ U_{pj+s}V_{pj+s}.
\end{equation}
On the reflected pairs $r+s=p-1$, the fraction is a signed entry of $T_n$. Elsewhere the denominator is a unit. Hence
\[
 U^{-1}T_NU\equiv K+NE\pmod{p^{2a}},\qquad
 K=\begin{cases}T_n\otimes S,&p>2,\\ (T_nJ)\otimes S,&p=2.\end{cases}
\]
Here $E$ vanishes on reflected pairs. Elsewhere it is the fraction in \eqref{digit} with the numerator factor $N$ removed. On those entries the error actually lies in $p^{3a}\Z_p$.

For odd $p$ each reflected pair of distinct digits contributes eigenvalues $1,-1$ to $S$, and the middle digit contributes $\epsilon_p$. Thus $\det(I+tK)=\mathcal R_p(D_n)$. For $p=2$, $S^2=-I$ and $(T_nJ)^2=I$. Grouping the two digits separately gives off-diagonal blocks $-tT_nJ,tT_nJ$ in $I+tK$, so $\det(I+tK)=(1+t^2)^n$.

Every term containing two perturbation factors is divisible by $p^{2a}$. Factoring out $I+tK$ and using the linear term of the determinant gives
\begin{equation}\label{linear}
 D_N(t)\equiv\det(I+tK)
 \left(1+Nt\sum_{l\ge0}(-t)^l\operatorname{tr}(K^lE)\right)\pmod{p^{2a}}.
\end{equation}
For odd $l$ the trace vanishes since $S^l$ is supported on reflected pairs. For even $l$ we need another $a$ powers of $p$.

\subsection{Odd primes}
A restricted series has coefficients in $\Z_p$ tending to zero $p$-adically. Modulo any fixed power of $p$ it reduces to a polynomial. This permits substitution of affine arguments and finite summation below. Set
\[
 F_n(f)_{ij}=A_n(i)B_n(j) f(i+j+1),\qquad
 H_{n,h}(f)=\operatorname{tr}(T_n^{2h}F_n(f)).
\]
The next lemma removes one base-$p$ digit at the cost of one power of $p$. The extra precision for $h=0$ will be used in Theorem~\ref{sunlift}.

\begin{lemma}\label{desc}
For odd $p$, odd restricted $f$ and $h\ge0$ one has $p^{v_p(n)}\mid H_{n,h}(f)$. More precisely, if $n=pu$, $c=v_p(n)\ge1$, then
\[
 H_{n,h}(f)\equiv H_{u,h}(\mathcal L f)\pmod{p^c},\quad
 (\mathcal L f)(z)=\sum_{r=0}^{p-1}(-1)^r f(pz+2r+1-p).
\]
For $h=0$ this congruence holds modulo $p^{2c}$.
\end{lemma}
\begin{proof}
Apply \eqref{digit} at size $n$. Modulo $p^c$ the conjugating diagonal is the identity, so $T_n^{2h}\equiv T_u^{2h}\otimes I$ since $S^2=I$. In the trace only equal last digits remain. The two binomial factors then contribute $A_u(i)B_u(j)(-1)^r$ modulo $p^c$, proving the recurrence. For $h=0$ only diagonal entries of $F_n$ occur. The two omitted unit factors have the same index and their product is $1$ modulo $p^{2c}$.

Pairing $r$ with $p-1-r$ shows that $\mathcal L f$ is odd. Its coefficient of degree $d\ge1$ is divisible by $p^d$. Hence $\mathcal L f/p$ is again odd and restricted. Induction on $c$, starting with the integral case $c=0$, proves the divisibility.
\end{proof}

Since $K^{2h}=T_n^{2h}\otimes I$, taking the trace over the digit gives
\[
 \operatorname{tr}(K^{2h}E)=H_{n,h}(f_p),\quad
 f_p(z)=\sum_{\substack{0\le r<p\\2r+1\ne p}}\frac{(-1)^r}{pz+2r+1-p}.
\]
Pairing opposite shifts gives an odd restricted series divisible by $p$. Lemma~\ref{desc} applied to $f_p/p$ supplies $v_p(n)=a-1$ further powers. This proves \eqref{recur} for odd primes.

\subsection{The prime two}
Here $K^2=-I$, so only $\operatorname{tr}E$ is needed. Write $W_n(i)=(-1)^i A_n(i)B_n(i)$. Summing the two diagonal digits in \eqref{digit} gives
\[
 \operatorname{tr}E=2\sum_{i=0}^{n-1}W_n(i)g(2i+1),\qquad
 g(z)=\frac1{4z^2-1}.
\]
Indeed the difference of the two reciprocals is $1/(2z-1)-1/(2z+1)$. We keep track of the exact valuation because it determines sharpness.

\begin{lemma}
For every even restricted series $g\equiv1\pmod2$ coefficientwise,
\[
 v_2\left(\sum_{i=0}^{n-1} W_n(i)g(2i+1)\right)=v_2(n).
\]
\end{lemma}
\begin{proof}
For odd $n$ only $i=0$ has odd weight. Indeed the parity criterion from the binary expansion of $(1+x)^m$ modulo two says that $B_n(i)$ odd requires the bits of $i$ to be contained in $n-1$. Likewise $A_n(i)$ odd requires addition of $i$ and $n$ without carries. For odd $n$ these are incompatible for $i>0$.

For $n=2u$ and $c=v_2(n)$ the product formula gives
$W_n(2i+r)\equiv W_u(i)\pmod{2^{2c}}$ for both digits $r$. Thus the sum is congruent modulo $2^{2c}$ to twice the sum at size $u$ with $g$ replaced by
\[
 (\mathcal A g)(z)=\tfrac12\bigl(g(2z-1)+g(2z+1)\bigr).
\]
On every even monomial this average has constant term one and positive-degree coefficients divisible by four, with all odd powers absent. By linearity and convergence $\mathcal A g$ is again even, restricted and congruent to one. The induction hypothesis gives valuation $c$ for twice the smaller sum. Since $2c\ge c+1$, the valuation is exact.
\end{proof}

Our $g$ satisfies the lemma, so $v_2(\operatorname{tr}E)=a$. This proves the remaining case of \eqref{linear}. At $p=2$ no diagonal digit pair is reflected. The stronger off-reflection precision in \eqref{digit} therefore gives
$C_N\equiv N\operatorname{tr}E\pmod{2^{3a}}$. As $3a>2a$, this completes Theorem~\ref{lift}.

\section{The first correction to the Delannoy sum}\label{correction}
\begin{proof}[Proof of Theorem~\ref{sunlift}]
Set $N=p^a$, $n=p^{a-1}$. We compute the trace of \eqref{digit} one power further. We separate the middle digit, where the denominator need not be a unit.

\paragraph{The other digits.}
Their total is $NH_{n,0}(f_p)$ modulo $p^{3a}$. Expanding the paired fractions gives
\[
 f_p(z)/p\equiv c_p z\pmod{p^2},\qquad
 c_p=-\sum_{\substack{0\le r<p\\2r+1\ne p}}\frac{(-1)^r}{(2r+1-p)^2}.
\]
The operator $\mathcal L$ sends $z$ to $pz$. The stronger assertion of Lemma~\ref{desc} yields
$H_{p^b,0}(z)\equiv p^b\pmod{p^{b+1}}$ by induction from $H_{1,0}(z)=1$, since $2b\ge b+1$ for $b\ge1$. The remainder after removing $c_pz$ from $f_p/p$ is $p^2$ times an odd restricted series. The divisibility part of the lemma now shows that the contribution divided by $p^{2a}$ is $c_p$ modulo $p$.

For $p\ge5$ Fermat's theorem gives
$c_p\equiv-\sum_{r=0}^{p-1}(-1)^r(2r+1)^{p-3}\pmod p$.
The omitted middle term can be included since $p-3>0$. Taking the derivative of order $p-3$ at zero in
\[
 \sum_{r=0}^{p-1}(-1)^r e^{(2r+1)x}
 =\tfrac12(1+e^{2px})\operatorname{sech}x
\]
gives $c_p\equiv-E_{p-3}\pmod p$. Directly $c_3=-1/2\equiv1\pmod3$.

\paragraph{The middle digit.}
For $k=pi+(p-1)/2$ the diagonal entry is $\epsilon_p (T_n)_{ii}U_kV_k$. Subtracting $\epsilon_p C_n$ removes the constant terms. Expanding $\prod_{l\le k,\,p\nmid l}(1-N^2/l^2)$, the remaining contribution divided by $p^{2a}$ is congruent modulo $p$ to
\[
 -\epsilon_p\sum_{i=0}^{n-1}(T_n)_{ii}
 \left(i\sum_{l=1}^{p-1}l^{-2}+\sum_{l=1}^{(p-1)/2}l^{-2}\right).
\]
For $p\ge5$ inversion permutes the nonzero residues, whose squares sum to zero modulo $p$. Pairing $l$ with $p-l$ handles the half sum. For $p=3$ the parentheses equal $2i+1$ modulo three. The identity
$(2i+1)(T_n)_{ii}=nA_n(i)B_n(i)$ kills this term for $a\ge2$, while at $a=1$ it contributes one. Adding the two parts proves the formula. The sharpness assertion follows by taking the linear coefficient in \eqref{recur}.
\end{proof}

If $p\ge5$ divides $E_{p-3}$, this argument gives extra divisibility for the linear coefficient only. It leaves the optimal modulus for the full polynomial open in this case.

\paragraph{Numerical check.}
For $N=6$ the determinant gives
\[
 D_6(t)=1+2084t+91139t^2+266312t^3+91139t^4+2084t^5+t^6.
\]
Thus $D_6(1)=452760$, also obtained from the factorial product in \cite[(3.5)]{DF}. The sixth number in the printed list \cite[(3.6)]{DF} appears to contain an extra digit.

\paragraph{Verification and use of AI.}
ChatGPT assisted with the derivations, computations and writing. Claude reviewed all proofs in version 2 line by line, including the Euler-number calculation in Section~6, verified Theorem~\ref{sunlift} numerically using direct sums of central Delannoy numbers, and compared equations (2.2), (3.4) and (3.6) of \cite{DF} with their use here. This manuscript has not been formally verified or peer reviewed.

\end{document}